\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Gaussian perturbations of deterministic measurement arrays at the phase retrieval threshold},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{^{\mathsf T}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}
\newcommand{\smin}{\sigma_{\min}}

\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}

\allowdisplaybreaks[2]
\title[Gaussian perturbations of measurement arrays]{Gaussian perturbations of deterministic measurement\\ arrays at the phase retrieval threshold}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{document}
\begin{abstract}
Add a matrix with independent $N(0,\tau_m^2/m)$ entries to any
deterministic $(2m-1)\times m$ real array with row lengths at most
one. If $0<\tau_m\le1$ and $m\sqrt{\log m}\,\tau_m\to\infty$, the
$m$th root of the worst least singular value of the square row
blocks converges almost surely to $1/4$. The bounds on failure
probability are uniform in the deterministic array. We also count
exponentially small restrictions, allow other fixed aspect ratios
and give a version for a fixed number of extra rows. The proof
uses angular packing to find hyperplanes near prescribed means,
and a regularized inverse trace estimate to control dependence
after perturbation. The unperturbed exponential conjecture remains
open.
\end{abstract}
\maketitle

\section{The law under perturbation}

For a real $n\times m$ matrix $M$ and an integer $k\ge1$ put
\[
 b_k(M)=\min_{|B|=m+k-1}\smin(M_B),\qquad
 Z_k(M,a)=\#\{B:|B|=m+k-1,\ \smin(M_B)\le e^{-am}\}.
\]
Here $M_B$ is the restriction to the indicated rows and $\smin$ is
the least of the $m$ singular values. We assume $n\ge m+k-1$.
With natural logarithms write
\[
       h(\gamma)=\gamma\log\gamma-(\gamma-1)\log(\gamma-1)
                                      \qquad(\gamma>1).
\]

\begin{theorem}\label{th:main}
Fix $k\ge1$ and suppose $n/m\to\gamma\in(1,\infty)$.
Let $A$ be any deterministic real $n\times m$ array with row lengths
at most one and let
\begin{equation}\label{eq:model}
       M=A+\frac{\tau}{\sqrt m}G,\qquad 0<\tau=\tau_m\le1,
\end{equation}
where $G$ has independent real standard Gaussian entries. Assume
\begin{align}
  m\sqrt{\log m}\,\tau&\longrightarrow\infty
                                            &&\text{if }k=1,
                       \label{eq:square}\\
  \tau&\ge m^{-1/2-1/k+\delta}
       \quad\text{eventually for some fixed }\delta>0
                                            &&\text{if }k\ge2.
                       \label{eq:tall}
\end{align}
Then almost surely
\begin{equation}\label{eq:rate}
       \frac{\log b_k(M)}{m}\longrightarrow-\frac{h(\gamma)}k ,
       \qquad
       \frac{\log Z_k(M,a)}m\longrightarrow h(\gamma)-ka
                 \quad\left(0<a<\frac{h(\gamma)}k\right).
\end{equation}
The count is eventually positive for each such $a$.
For fixed $a$ and fixed positive accuracy the failure probabilities
are summable uniformly over $A$. The limits also hold with the
maximum row norm scaled to one, or with each row scaled to norm one.
\end{theorem}

The deterministic center may be different at each size, including
centers with rank deficiency or repeated rows. No independence
between dimensions is needed. Uniformity means a bound on the
supremum of the failure probabilities. The center is chosen before
the Gaussian entries are known.

For real amplitude measurements let
\[
 \alpha(M)=\inf_{x\ne\pm y}
       \frac{\norm{|Mx|-|My|}_2}
       {\min(\norm{x-y}_2,\norm{x+y}_2)} .
\]
At $n=2m-1$, $\alpha(M)=b_1(M)=\omega(M)$ in the notation of Balan
and Wang \cite{BW} for full-spark matrices. A matrix is full spark
if all its square $m$-row blocks are invertible. This holds almost
surely in \eqref{eq:model}.

\begin{corollary}\label{co:phase}
Let $n=2m-2+k$ with $k$ fixed and impose \eqref{eq:model} and
the corresponding noise assumption of Theorem~\ref{th:main}.
Then almost surely
\[
       \alpha(M)^{1/m}\longrightarrow 4^{-1/k},\qquad
       \left(\frac{\norm M}{\alpha(M)}\right)^{1/m}
                              \longrightarrow 4^{1/k}.
\]
Both row normalizations in the theorem are allowed. Here $\norm M$
is the operator norm and the ratio is the condition number for
amplitudes modulo sign.
\end{corollary}

For $k=1$ one may for example take $\tau=1/m$. Thus even for
deterministic designs with substantially larger unperturbed scores,
independent perturbations of typical row length $1/m$ yield the
Gaussian exponential rate. This concerns perturbations of the
measurement vectors themselves. It makes no distributional assertion
about errors in measured amplitudes or about a laboratory calibration
process.

\subsection*{Prior results and the deterministic question}

The real Gaussian rate was obtained by Shmalo \cite{Sh}.
H\"aggblom \cite{Ha} localizes the critical Gaussian minimum much
more precisely, on the scale
$1/(\sqrt m\binom{2m-1}m)$ for independent standard entries.
For bounded-density subgaussian entries see Yang, Wen and Shmalo
\cite{YWS} and Wen, H\"aggblom and Yang \cite{WHY}. The latter
establish the logarithmic law for centered, variance-one independent
copies of a common variable and also allow growing surplus in an
appropriate range. We use the idea of testing many hyperplane
normals against independent rows, as in \cite{YWS,WHY}. Our entries
can have unrelated means, arbitrarily prescribed subject to the row
bound. The variance in a row can tend to zero. A centered
small-interval lower bound need not hold in a fixed direction.

Balan and Wang \cite[Conjecture 5.1]{BW} ask whether some
$C>0$, $\beta\in(0,1)$ give $b_1(A)\le C\beta^m$ for every
full-spark critical array with maximum row norm one. Theorem
\ref{th:main} does not cover $\tau=0$. In fact the two-circle
arrays in \cite{E} have unperturbed lower exponential base greater
than $0.4784$, even with unit rows and scalar column Gram matrix.
The conclusion at base $1/4$ could not hold for those centers
without perturbation. In the opposite direction, for any fixed
center $A$, every perturbation $D$ obeys
\[
                    |b_k(A+D)-b_k(A)|\le\norm D
\]
by testing each block on unit vectors. If $\tau=o(b_k(A))$,
\eqref{eq:model} therefore preserves the score to relative error
$o(1)$ almost surely, by the Gaussian norm estimate below. We give
sufficient conditions for the exponential law, without asserting a
sharp transition in the perturbation size.

\subsection*{Proof strategy}
First reserve a small set of rows and work on their common kernel
to bound the norm of the remaining mean matrix. Reserve further
rows for the final tests. Most pairs of candidate hyperplanes have
more angular separation than the operator norm estimate alone gives.
This follows from a trace bound for uniformly sampled row blocks,
used on the overlap of two hyperplanes. A separate packing argument
in a two-dimensional quotient supplies many disjoint groups of test
rows with large lists of candidate normals on which the prescribed
means are small. We need both the angular estimate and the number
of available tests when \eqref{eq:square} is close to its lower
scale.

\section{Uniform row samples and angles}\label{sec:angle}

Constants in what follows may depend on fixed dimension ratios,
$k$, a fixed norm bound and other fixed parameters indicated in the
arguments. We write $c,C$ for positive constants whose values can
change. Gaussian matrices $G'$ with at most $Cm$ rows and columns
satisfy
\begin{equation}\label{eq:gaussnorm}
    \Pr\{\norm{G'}>C'\sqrt m\}\le e^{-cm}
\end{equation}
with a suitable $C'$. Indeed take $1/4$-nets of both unit spheres
of cardinalities at most $9^{Cm}$ by ball packing. The norm is at
most twice the maximum of the corresponding scalar tests, each a
standard Gaussian in law.

\begin{lemma}\label{le:trace}
Let $F$ be a deterministic $l\times(p+1)$ matrix with
$\norm F\le B$, where $p,l-p\ge b m$ and $l\le Bm$ for constants
$b,B>0$. Take a uniform $p$-set $T$ of its rows. For an integer
$1\le r\le p$ put $\lambda=(r/m)^2$. Then
\begin{equation}\label{eq:reg}
 \Pr\left\{\tr\left(\lambda(F_T F_T\T+\lambda I)^{-1}\right)
                           < c r\right\}
          \le C m e^{-c r}.
\end{equation}
\end{lemma}
\begin{proof}
Expose $T$ in random order and divide into groups of sizes between
$r$ and $2r$ by adding any remainder to the preceding group.
Write $D$ for the trace in \eqref{eq:reg}. On $D<r$, deletion
of any one group, leaving rows $W$, gives
\[
 P_W=\lambda(F_W\T F_W+\lambda I)^{-1},\qquad
                         \tr P_W\le4r .
\]
Indeed the trace before deletion on the column side is $D+1$.
Deleting one row increases it by at most one, since the difference
is positive semidefinite of rank at most one and norm at most one.

For each group condition on $W$. If $\tr P_W\le4r$ then, with
$f_i\T$ the rows of $F$,
$\sum_i f_i\T P_W f_i\le 4B^2 r$. Choose $C_0$ sufficiently large.
Among the remaining $l-|W|$ indices at most a fraction $1/16$ have
$f_i\T P_W f_i>C_0 r/m$. The group is a uniform sample without
replacement from these remaining indices. For size $s$, the
probability that at least half are exceptional is at most
$2^s(1/16)^{s/2}$. This bounds the probability of the joint event
that the trace condition on $P_W$ holds and the group fails the
test, without conditioning on $D$.

Except with probability at most $C m e^{-cr}$, if $D<r$ at least
$p/2$ selected rows pass their tests. For each passing $i$ the
$i$th diagonal entry contributing to $D$ is
\[
       \frac{\lambda}{\lambda+f_i\T P_{T\setminus\{i\}} f_i}
       \ \ge\ \frac{\lambda}{\lambda+C_0 r/m}\ \ge\ c r/m .
\]
The identity is the Schur complement formula, and
$P_{T\setminus\{i\}}\preceq P_W$. Summing gives $D\ge c r$.
\end{proof}

Consider a pool of $l$ rows in dimension $d$, written as a matrix
\begin{equation}\label{eq:pool}
       Y=D_0+\frac{\tau}{\sqrt m}G',\qquad \norm{D_0}\le B,
           \quad d,\ l-d\ge b m,\quad l\le Bm ,
\end{equation}
with $G'$ standard Gaussian as in \eqref{eq:model}. Let $\cS$
consist of all $(d-1)$-subsets of the pool, and write $D=|\cS|$.
Choose unit normals $x_S$ to their rows measurably. Only absolute
values will matter. Put
\[
             s(S,T)=\sqrt{1-\langle x_S,x_T\rangle^2}.
\]
Call a pair distant if $p=|T\setminus S|\ge b' m$ for a fixed
$b'>0$. The constants below may also depend on $b'$.

\begin{lemma}\label{le:angles}
Take $r=\lceil m^\rho\rceil$ for a fixed $0<\rho<1$ and put
$u=\min(1,\tau\sqrt{m/r})$. Except with probability at most
$C e^{-cr}$,
\begin{align}
 s(S,T)&\ge c\tau &&\text{for every distant pair},
                                     \label{eq:coarse}\\
 s(S,T)&\ge c u &&\text{for all but at most }D^2 e^{-cr}
                      \text{ distant ordered pairs}.\label{eq:fine}
\end{align}
\end{lemma}

\begin{proof}
With failure probability at most $e^{-cm}$ we have $\norm Y\le C$
by \eqref{eq:gaussnorm}. For a fixed distant pair condition on the
rows in $S$. The vector $g=Y_{T\setminus S}x_S$ is Gaussian in
$\R^p$ with covariance $(\tau^2/m)I$ and arbitrary mean. For small
$w>0$,
\[
       \Pr\{\norm g\le w\tau\mid Y_S\}\le(Cw)^p
\]
by maximum density times ball volume, using $p\ge b'm$.
But $\norm g\le \norm Y\,s(S,T)$ by projecting off $x_T$.
A union bound over at most $4^l$ ordered pairs proves
\eqref{eq:coarse} for sufficiently small fixed $w$.

For the second assertion first sample a uniform pair with prescribed
$p\ge b'm$, independently of $Y$. Given the common indices
$I=S\cap T$, their orthogonal complement $V=\ker Y_I$ has
dimension $p+1$. In an orthonormal basis of $V$ take the remaining
$l-|I|$ rows of $Y$ restricted to $V$. The rows $T\setminus S$
form a uniform sample of $p$ of them, even conditional on the whole
array and $I$. There are $l-d+1$ unsampled rows. Thus the matrix
$W$ of the $p$ sampled restrictions satisfies
\[
             \tr\left(\lambda(WW\T+\lambda I)^{-1}\right)
                          \ge c_0 r,\qquad \lambda=(r/m)^2,
\]
except with probability at most $C e^{-cr}$ by
Lemma~\ref{le:trace} on $\norm Y\le C$.

Now express $W$ in the direction $x_S$ and its orthogonal complement
within $V$, as $[g\ \ L]$. Use a basis determined by the indices
and $Y_S$ alone. Dropping $g$ only increases the trace, so
\begin{equation}\label{eq:drop}
        P=\lambda(LL\T+\lambda I)^{-1},\qquad
                   \tr P\ge c_0r
\end{equation}
with the same probability bound. Conditional on the indices,
$Y_S$ and $L$, the vector $g$ still has covariance
$(\tau^2/m)I$ and is Gaussian. We use only the event
\eqref{eq:drop} in this conditioning, since the norm event on $Y$
could depend on $g$.

The eigenvalues of $P$ lie in $[0,1]$. For independent standard
Gaussian $Z_i$, arbitrary shifts $v_i$ and these eigenvalues $p_i$,
\[
  \E\exp\left(-\sum_i p_i(Z_i+v_i)^2\right)
   \le \prod_i(1+2p_i)^{-1/2}
   \le e^{-(\log 3)\tr P/2}.
\]
This follows by completing the square and concavity of the logarithm.
Consequently $g\T P g\ge c r\tau^2/m$ except with probability
$C e^{-cr}$, including possible failure of \eqref{eq:drop}.
Almost surely $L$ is invertible, and the normal to the rows of
$W$ in $V$ is proportional to $(1,-L^{-1}g)$. Hence
\[
 \frac{s(S,T)^2}{1-s(S,T)^2}=\norm{L^{-1}g}^2
             \ge \lambda^{-1}g\T P g \ge c\tau^2 m/r .
\]
The bound is uniform in the prescribed $p$. Averaging over $p$ and
using Markov's inequality on the fraction of exceptional pairs,
with a smaller exponent, proves \eqref{eq:fine}.
\end{proof}

\section{Hyperplanes near the prescribed means}

Consider $l+t$ rows in dimension $d$ with deterministic mean rows
$a_i\T$, operator norm of the mean matrix at most $B$ and independent
centered Gaussian perturbations with covariance $(\tau^2/m)I$. Assume
$d,l-d,t\ge b m$ and $l+t\le Bm$. Choose a uniform set $\cP$
of $t$ test indices independently of the perturbations and let the
other $l$ indices form the pool. Reveal only the pool noises and
use $\cS,D,x_S$ as in \eqref{eq:pool}.

\begin{lemma}\label{le:lists}
Except with probability $C e^{-cm}$, there are at least $c m$
disjoint $k$-sets $J\subset\cP$, each with a list
$\cS_J\subset\cS$ of size at least $c D m^{-k}$ satisfying
\begin{equation}\label{eq:centers}
      |\langle a_j,x_S\rangle|\le
           C(\tau+m^{-1})/\sqrt m\qquad(j\in J,\ S\in\cS_J).
\end{equation}
The sets and lists can be chosen using only the means, the split
and the revealed noises.
\end{lemma}

\begin{proof}
Take a uniform $(d-2)$-set $H$ from the pool. Equivalently choose
$H$ first and sample $\cP$ uniformly from its complement.
Conditional on $H$ and its noisy rows, project the remaining means
onto the orthogonal two-plane. Their sum of squared lengths is at
most $2B^2$ by the operator norm bound. There are at least $c m$
projections of length at most $C/\sqrt m$. Divide their angles
modulo $\pi$ into intervals of length at most $C'/m$, assigning
an arbitrary direction at zero. For $C'$ sufficiently large, forming
disjoint groups of $k+1$ within each interval gives at least $cm$
groups, since at most $k$ indices per interval remain unused.

In each group designate an index $i$ of greatest projected length
and let $J$ consist of the other $k$ indices. We require $i$ to
belong to the pool, $J$ to the tests, and the projected perturbation
at $i$ to have length at most $2\tau/\sqrt m$. With failure
probability $C e^{-cm}$ at least $cm$ groups meet these requirements.
Indeed we may first label each available row as a test independently
at probability $t/(l+t-d+2)$. Disjoint groups then pass independently
with probabilities bounded below, using the two-dimensional Gaussian
law. The binomial lower tail is exponentially small, and conditioning
on exactly $t$ labels costs at most a factor $l+t+1$ since $t$ is
a mode. In this argument all noise variables can be generated, but
passage of a group with the specified split is tested solely on a
pool row.

For each passing group use $S=H\cup\{i\}$. Each projected mean from
$J$ differs from a multiple of the projected mean at $i$, with
multiplier of absolute value at most one, by at most $C m^{-3/2}$.
The normal $x_S$ in this plane kills the noisy projection at $i$.
This gives \eqref{eq:centers}.

By Markov's inequality, except with probability $C e^{-cm}$
over the split and pool, at least half of all $H$ have $cm$
passing groups. The number of $H$ is
$\binom{l}{d-2}\asymp D$. Record the resulting occurrences $(H,i,J)$,
at least $c m D$ in all. For each fixed test index there are at
most $C D$ occurrences containing it, by disjointness for each
$H$. Discard the $J$ with fewer than $c_1 D m^{1-k}$ occurrences.
As there are at most $C m^k$ choices, a sufficiently small $c_1$
leaves at least $c m D$ occurrences. Greedily take disjoint $J$,
removing at most $C k D$ occurrences at each choice. For each
chosen $J$, the same $S$ arose at most $d-1$ times, one per
possible $i\in S$. This gives the required list sizes.
\end{proof}

\begin{lemma}\label{le:hit}
In the setting of Lemma~\ref{le:lists}, impose
\eqref{eq:square} or \eqref{eq:tall} as appropriate. Suppose
$a>0$, $\zeta>0$ are fixed and
\begin{equation}\label{eq:many}
                     \log D\ge (ka+\zeta)m .
\end{equation}
Let $Y_j$ denote the noisy vector at test index $j$. Except with
probability at most $C\exp(-c m^{c'})$ for some $c'>0$, there is
a $k$-set $J$ of test indices for which at least
$D\exp(-kam-o(m))$ distinct $S$ satisfy
\begin{equation}\label{eq:hit}
         |\langle Y_j,x_S\rangle|\le e^{-am}/\sqrt{k}
                                     \qquad(j\in J).
\end{equation}
The $o(m)$ may be taken uniform in the mean matrix.
\end{lemma}

\begin{proof}
Take $\rho=1/3$ for $k=1$ and
$\rho=\min(\delta,1/2)$ for $k\ge2$ in Lemma~\ref{le:angles}.
Choose $b'>0$ so small that there are at most
$D e^{\zeta m/2}$ ordered pairs that are not distant, including
identical pairs. Indeed for fixed $S$ the number is bounded by
\[
    \sum_{0\le p<b'm}\binom{d-1}p\binom{l-d+1}p
\]
and $\binom np\le(en/p)^p$ for $p>0$.
Condition on a split and pool satisfying both preceding lemmas on
angles and lists. Their joint failure probability is at most
$C e^{-c m^\rho}$.

For one of the disjoint choices $J$, let $X$ count the successes
in \eqref{eq:hit} for $S\in\cS_J$. Put $L=|\cS_J|$ and
\[
       v=\frac{\sqrt m}{\tau\sqrt k}\,e^{-am}.
\]
We have $0<v<1$ eventually and $\log v=-am+O(\log m)$.
By \eqref{eq:centers}, for each $S$ the probability of success is
at least
\[
      c v^k \exp\big(-C(1+1/(m\tau))^2\big)
                            \ \ge\ v^k m^{-o(1)} .
\]
Indeed use the minimum Gaussian density on each interval after
standardization. Here the exponent loss is $o(\log m)$ by the
assumptions on $\tau$. Thus $\E X\ge L v^k m^{-o(1)}$.
The joint probability for two distinct candidates is at most
\[
         \min\left(Cv^k,\;\frac{C v^{2k}}{s(S,T)^k}\right)
\]
using the maximum densities in one and two dimensions for each
independent test row. For identical candidates use the first bound.

With $u=\min(1,\tau\sqrt{m/r})$ as in Lemma~\ref{le:angles} we get
\[
  \E X^2\le C D e^{\zeta m/2} v^k
       + C D^2 e^{-cr} v^{2k}\tau^{-k}
       + C L^2 v^{2k}u^{-k}
          \le C' L^2 v^{2k}u^{-k}.
\]
The first term is absorbed by \eqref{eq:many}, and the second
by $r=\lceil m^\rho\rceil$, since $D/L$ and $1/\tau$ grow at most
polynomially. Cauchy--Schwarz on $X\ge\E X/2$ gives a probability
of at least $u^k m^{-o(1)}$ for this event.

The $cm$ choices of $J$ use disjoint, still independent rows.
For $k=1$, $m u\ge m^{1/3-o(1)}$ by \eqref{eq:square}.
For $k\ge2$, $m u^k\ge c\min(m,m^{k(\delta-\rho/2)})$.
Hence the probability that none of the choices gives the required
count is at most $\exp(-c m^{c'})$. This proves the lemma, including
the failures of the pool estimates.
\end{proof}

\section{Proof of the logarithmic laws}

We explain the reduction to a bounded mean operator. We use the
following consequence of the Marcus--Spielman--Srivastava partition
theorem \cite[Corollary 1.5]{MSS}, also used for erasures in
\cite{N}.

\begin{lemma}\label{le:reserve}
For each fixed $\eps>0$ there is a deterministic set $U$ of at
most $\eps m$ row indices such that
\[
        A\T A\preceq C_\eps(I+A_U\T A_U).
\]
Here the constant may depend also on an upper bound for $n/m$.
\end{lemma}
\begin{proof}
Choose a fixed integer $q$ with $n/q\le\eps m$, and then $b>0$
so large that $(q-1)(q^{-1/2}+b^{-1/2})^2<1$. Let
$R=(A\T A+bI)^{-1/2}$. The rows of $AR$ have squared lengths at
most $1/b$ and their outer products sum to at most $I$. Complete
the sum to $I$ using eigenvectors of the difference with repeated
small weights. The partition theorem gives $q$ parts, each having
outer product sum bounded by $(q^{-1/2}+b^{-1/2})^2 I$.
The sum for any part thus dominates $c I$ with $c>0$ by subtracting
the others. Choose the part with fewest original rows $U$.
All added vectors together contribute $bR^2$. This gives
$R(A_U\T A_U+b I)R\succeq c I$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
For the upper bound on the count, fix a set $B$ of $m+k-1$ rows.
If $\smin(M_B)\le s$, some column has distance at most $\sqrt m\,s$
to the span of the others. Take a maximal absolute coordinate of a
unit minimizing vector. Conditional on the other columns the
projection of the chosen column onto their orthogonal complement
has a $k$-dimensional Gaussian law with covariance $(\tau^2/m)I$
almost surely, for each fixed choice of column. A union bound and
the density bound give
\begin{equation}\label{eq:one}
             \Pr\{\smin(M_B)\le s\}\le C_k m (ms/\tau)^k .
\end{equation}
Since $1/\tau$ grows at most polynomially and
$\binom n{m+k-1}=\exp((h(\gamma)+o(1))m)$ by Stirling's formula,
\[
             \E Z_k(M,a)\le\exp\big((h(\gamma)-ka+o(1))m\big).
\]
This gives the desired upper exponential bound on the count by
Markov's inequality with exponentially small failure probability.
For $a>h(\gamma)/k$ it also gives the lower bound on $b_k(M)$.

Fix $0<a<h(\gamma)/k$ and a small $\eta>0$ with
$h(\gamma)-ka>2\eta$. Let $U$ be as in Lemma~\ref{le:reserve}
and set
\[
       d=m-|U|,\qquad t=\lfloor\eps m\rfloor,\qquad
       l=n-|U|-t .
\]
Choose $\eps$ sufficiently small depending on $\eta,\gamma$. Then
$d,l-d,t$ are all bounded below by positive multiples of $m$.
Moreover
\begin{equation}\label{eq:entropy}
       \log D=\log\binom l{d-1}\ge (h(\gamma)-\eta)m
\end{equation}
for large $m$, by continuity of the exponential rate for binomial
coefficients.

Reveal only the noises on $U$. With failure probability at most
$e^{-cm}$ their operator norm in \eqref{eq:model} is bounded by a
constant. Hence on $\ker M_U$ we have
$\norm{A_U x}\le C\norm x$, and Lemma~\ref{le:reserve} gives
$\norm{Ax}\le C'\norm x$ there. Use an orthonormal basis of this
kernel, which has dimension $d$ almost surely. In the resulting
coordinates the remaining $l+t$ rows have bounded mean operator
norm and independent Gaussian errors with covariance $(\tau^2/m)I$,
conditional on the revealed rows.

Apply Lemma~\ref{le:hit} with a uniform split and
$\zeta=h(\gamma)-ka-\eta$. For each of the successful $S$, the
unit vector represented by $x_S$ kills the rows on $U$ and $S$ and
has norm of evaluations at most $e^{-am}$ on $J$. The sets
$U\cup S\cup J$ are distinct, of size $m+k-1$. It follows that
\[
     Z_k(M,a)\ge\exp\big((h(\gamma)-ka-\eta)m-o(m)\big)
\]
outside an event of probability at most $C\exp(-c m^{c'})$.
The count belongs to the array alone, so the bound holds also
after integrating out the auxiliary split. This proves both bounds
for any fixed accuracy, using $a$ arbitrarily close to
$h(\gamma)/k$ from below to bound the minimum from above.

All failure bounds are summable and independent of the particular
admissible $A$. Apply Borel--Cantelli at countably many accuracies
and rational $a$, then monotonicity for the intervening $a$.
The maximum row length of $M$ is bounded with exponentially high
probability by \eqref{eq:gaussnorm}. The minimum row length is at
least $c\tau$ with the same type of bound, by maximum density times
ball volume and a union bound. Both rescalings therefore change
every singular value by at most polynomial factors in either
direction, retaining the count limits by monotonicity as well.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:phase}]
For $S\subset[n]$ put $\ell_S=\inf_{\norm x=1}\norm{M_Sx}$, zero
if $|S|<m$. The partition identity is
\begin{equation}\label{eq:amp}
        \alpha(M)^2=\min_S(\ell_S^2+\ell_{S^c}^2).
\end{equation}
Indeed the squared output distance is the minimum over $S$ of
$\norm{M_S(x-y)}^2+\norm{M_{S^c}(x+y)}^2$. This gives one inequality.
For a minimizing partition take $x-y$ and $x+y$ to be respective
unit minimizers, giving the reverse inequality. The upper Lipschitz
constant is $\norm M$, by the triangle inequality and by testing
against zero.

Taking a side of size $m-1$ gives $\alpha(M)\le b_k(M)$, and at
$k=1$ equality holds by monotonicity under adjoining rows.
For the other bound, partitions with a deficient side give a value
at least $b_k(M)$ after taking the square root. For partitions with
both sides of size at least $m$ write their sizes as $m+k_i-1$,
so $k_1+k_2=k$. The two restrictions are independent in
\eqref{eq:model}. Thus \eqref{eq:one} bounds the probability both
have least singular value at most $e^{-am}$ by
$\exp((-ka+o(1))m)$. There are at most $2^n$ partitions.
For $a>(\log4)/k$ the union bound is summable.
This proves the first limit, again also after the specified
rescalings. The operator norm has $m$th root tending to one since it
lies between the maximum row length and $\sqrt n$ times that
length. This proves the second limit.
\end{proof}

\section{A consequence for fixed designs}

Let $A_m$ be any prescribed unit-row critical arrays for which
$\liminf b_1(A_m)^{1/m}\ge\beta>1/4$. Take $\tau=1/m$ and normalize
each perturbed row back to length one, obtaining $\widehat A_m$.
Then almost surely
\[
 \max_i\norm{(\widehat A_m-A_m)_{i,:}}=O(m^{-1}),\qquad
 \limsup_{m\to\infty}
       \left(\frac{b_1(\widehat A_m)}{b_1(A_m)}\right)^{1/m}
               \le\frac1{4\beta}.
\]
The first assertion follows from \eqref{eq:gaussnorm} and the fact
that renormalizing a perturbed unit vector at most doubles the size
of the change. The second follows from Theorem~\ref{th:main}.
Even if the unperturbed arrays were to disprove the universal
exponential conjecture by having base one, this particular type of
random perturbation would give base $1/4$. This implication leaves
the existence of such arrays undecided.

\end{document}